\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1.15in]{geometry}
\hypersetup{pdftitle={Largest denominators in Egyptian fractions: sharp asymptotics and prime-power exceptions},pdfauthor={Adan Allen},pdfkeywords={Egyptian fractions, reciprocal subset sums, prime powers, entropy}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\e}{\mathrm e}
\newcommand{\den}{\operatorname{den}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\card}{\#}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title[Largest denominators in Egyptian fractions]{Largest denominators in Egyptian fractions:\\sharp asymptotics and prime-power exceptions}
\author{Adan Allen}
\date{14 December 2026}
\subjclass[2020]{Primary 11D68; Secondary 11B75, 11N05}
\keywords{Egyptian fractions, prescribed largest denominator, reciprocal subset sums, prime powers, entropy, modular coverage}
\begin{document}
\begin{abstract}
For a fixed positive rational $r$, let $E_r(X)$ count the integers $1/r<n\le X$ that cannot occur as the largest denominator in a representation of $r$ by distinct unit fractions. We prove the counting formula
\[E_r(X)=\frac{X}{\log X}\bigl(\log\log X+\log\log\log X-\log H(\log\log X)+O_r(1)\bigr),\]
where $H(u)=\int_1^u c(v)v^{-2}\,dv$ and $c(v)$ is the logarithm of the number of distinct reciprocal subset sums of the integers in $[v/3,v]$. In particular $H(u)=(\log\log u)^{1+o(1)}$, giving Martin's predicted leading coefficient and a second logarithmic term with coefficient one. We give a short deduction of the leading asymptotic and a large-prime-base pointwise theorem from known denominator-height bounds and Martin's completion lemma. We also classify eventual exceptions for each fixed prime base, thereby correcting the unrestricted pointwise speculation in Martin's 2000 paper. The refined count uses a proportional-window entropy recursion and generic modular coverage; close earlier claims of Chen are discussed explicitly. This is a predominantly AI-generated research contribution; external human verification and priority remain unconfirmed.
\end{abstract}
\maketitle
\section{Introduction and results}
A positive integer $n$ is \emph{admissible} for $r\in\Q_{>0}$ if some finite set of distinct positive integers with maximum $n$ has reciprocal sum $r$. Let $E_r(X)$ count nonadmissible integers $1/r<n\le X$. Write $P^*(n)=\max_{p\mid n}p^{v_p(n)}$ for the largest prime power dividing $n$, with $P^*(1)=1$, and put $D_u=\lcm(1,\ldots,\lfloor u\rfloor)$ for $u\ge1$. All logarithms are natural except where explicitly indicated. Set $L=\log X$, $\lambda=\log L$, and define
\begin{align*}
 c(u)&=\log\card\left\{\sum_{k\in S}\frac1k:S\subseteq [u/3,u]\cap\N\right\},\quad u\ge1,\\
 H(u)&=\int_1^u\frac{c(v)}{v^2}\,dv,\qquad T(L)=\frac{L\log L}{H(\log L)}\quad(L>\e).
\end{align*}
Martin \cite{Martin}, Theorem 3 of the journal article (Theorem 4 of preprint v1), proved that $E_r(X)$ has order $X\log\log X/\log X$. His concluding discussion (journal p.~259; preprint p.~25) gives lower and upper limiting bounds 1 and 24 for the normalized count and predicts the leading coefficient one as a consequence of a stronger pointwise speculation. His 2009 slides \cite{MartinSlides} explicitly present the coefficient-one prediction for $r=1$. The older order-of-magnitude problem is recorded as Erd\H{o}s Problem 292 \cite{E292}.
\begin{theorem}\label{thm:count}
For every fixed $r\in\Q_{>0}$,
\begin{equation}\label{eq:count} E_r(X)=\frac{X}{L}\bigl(\log T(L)+O_r(1)\bigr).
\end{equation}
Moreover, $H(u)=(\log\log u)^{1+o(1)}$. Consequently
\[ E_r(X)=\frac{X}{\log X}\left(\log\log X+\log\log\log X+o(\log\log\log X)\right).\]
\end{theorem}
\begin{theorem}\label{thm:large}
For each fixed $r\in\Q_{>0}$ and $\epsilon>0$, there exist $p_0,n_0$ such that, if $n\ge n_0$, $P^*(n)=p^\nu$ with $p\ge p_0$, and $n=p^\nu t$ with $t\ge(\log p)^{1+\epsilon}$, then $n$ is admissible. The exponent $\nu$ is unrestricted.
\end{theorem}
\begin{theorem}\label{thm:fixed}
Fix $r\in\Q_{>0}$ and a prime $p$. For all sufficiently large $n$ with $P^*(n)=p^\nu$, write $n=p^\nu t$ with $p\nmid t$. If $t>p$, then $n$ is admissible. If $t<p$, then $n$ is admissible if and only if there exists $S\subseteq\{1,\ldots,t\}$ with $t\in S$ and $\sum_{k\in S}k^{-1}=0$ in $\F_p$.
\end{theorem}
Thus, for fixed $r,\epsilon$, the nonadmissible integers satisfying the threshold in Theorem~\ref{thm:large}, but without the restriction $p\ge p_0$, lie eventually on finitely many fixed-base rays $p^\nu t$ with $1\le t<p$. Retain exactly those rays satisfying the threshold and failing the subset test in Theorem~\ref{thm:fixed}. This is an eventual classification, not an effective bound for the onset. In particular $2^\nu$ is nonadmissible for $\nu>v_2(\den r)$, although $1>(\log 2)^{1+\epsilon}$. Martin's literal speculation without a large-base proviso is therefore false. Prime-power obstructions themselves are already known (see \cite{OEIS} for $r=1$).

\subsection*{Related work and scope}
The leading asymptotic and Theorem~\ref{thm:large} can be deduced by combining Martin's completion lemma with denominator-height results of Yokota \cite{Yokota} or Liu--Sawhney \cite{LS}. Section~\ref{sec:pointwise} gives the latter deduction explicitly. The initial-segment reduction from denominator heights to modular coverage is also used in Chen \cite[Lemma 2]{ChenPacking}. The closely related proportional-interval claims of Chen \cite{ChenDickman} provide another possible route to the large-base statement. We do not claim novelty for the height or initial-segment coverage estimates.

The refined count has particularly close antecedents in Chen \cite[Theorems 1.1--1.3, Sections 2--4 and Lemma 6.1]{ChenEntropy}, which gives claimed full-segment entropy recursions and generic modular coverage at the inverse-entropy scale. Chen's Sections 3--4 already use a Fourier-suppressing block, prime-average collision estimates, two disjoint high-entropy pools sampled uniformly over distinct rational values, and Cauchy--Schwarz to obtain ordinary full coverage (pp.~9--10). The related rational reconstruction mechanism also appears there and in Lemma 6.1. Our argument uses these same mechanisms in a proportional window $[x/3,x]$, with a window-specific entropy recursion and rectangular construction, and applies them to the prescribed-largest-denominator problem. We make no novelty claim for the two-pool or reconstruction method itself. Chen's record declares predominantly AI-generated text and no human understanding check. Conditional on the correctness of his coverage theorem, comparison of the full-segment entropy with the window entropy would also give the bounded-error endpoint formula with a short application of Martin's completion lemma (see Section~\ref{sec:comparison}). We do not rely on that preprint's correctness. For related full-segment entropy lower bounds, see the work of Bleicher--Erd\H{o}s discussed in \cite{BGMS}, and for a recent recursive upper-bound claim see \cite{YoungClaim}. For related modular coverage see \cite{Conlon}. No comprehensive first-proof claim is made. The results are about unrestricted distinct unit fractions, with no conditions on the gaps between consecutive denominators.

\subsection*{Methodology and contributor disclosure}
This work was produced in a predominantly AI-generated mathematical research campaign directed by the named human contributor. AI systems developed the mathematical arguments and drafted the text; a separate OpenAI Codex campaign examined the proofs and literature, and OpenAI ChatGPT assisted with editorial reconstruction. The human contributor selected the research objectives, directed the successive investigations and review, and is responsible for the decision to circulate the work and for responding to corrections. The independent assessment was an AI review, not human peer review or formal verification. Complete human understanding and comprehensive novelty have not been established. No computational experiment is used as evidence for the asymptotic theorems. We acknowledge the prior mathematical work cited herein.

\section{Completion and valuation layers}\label{sec:completion}
We use Martin's uniform completion lemma \cite[Lemma 17, p.~252]{Martin} (Lemma 18, p.~20 of the 1998 preprint v1). For a fixed compact interval $I\subset(0,\infty)$ there is a common onset such that, for sufficiently large real $z$ and every rational $s\in I$, if $P^*(\den s)<z/(\log z)^{23}$ then $s$ is a sum of distinct unit fractions with denominators at most $z$. The denominator is reduced.

For fixed $r$, put $Y=n/(\log n)^{24}$. If $P^*(n)\le Y$, then $s=r-1/n\in[r/2,r]$ and $P^*(\den s)\le\max(P^*(\den r),Y)$. Completion at $z=n/8$ is valid for large $n$ and yields admissibility. Otherwise $Q=p^\nu=P^*(n)>Y>\sqrt n$ is the unique maximal exact prime-power factor above $Y$ among distinct prime bases; smaller powers of $p$ may also exceed $Y$. All other prime-power factors of $n$ are at most $t=n/Q<(\log n)^{24}$.

Starting with $s=r-1/n$, correct all layers $j$ in decreasing order for which $p^j>Y$. Before correcting layer $j$ we have $p^js\in\Z_{(p)}$, where $\Z_{(p)}$ denotes the rationals with denominator coprime to $p$. Choose distinct positive $p$-units $k<n/p^j$ such that
\[\sum_k k^{-1}\equiv p^js\pmod p,\qquad s'=s-\sum_k\frac1{p^jk}.\]
Then $p^js'\in p\Z_{(p)}$, exactly the invariant required for the next layer. At the top the target is $-t^{-1}\ne0$ modulo $p$ for sufficiently large $n$, since $p^\nu>Y>P^*(\den r)$. At later layers a zero target permits the empty correction. Targets are recomputed after each subtraction. Distinct layers cannot repeat a denominator, because their exact $p$-adic valuations differ.

Every cofactor is smaller than $n/p^j<(\log n)^{24}$ in an active layer. At the end the reduced denominator has largest prime power at most
\[\max(Y,P^*(\den r),(\log n)^{24}).\]
This follows from the primewise maximum property of the lcm, without any need to bound the entire lcm. If all corrections have denominators at least $cn$ for a fixed $c>0$, their total reciprocal mass is $O_c((\log n)^{25}/n)=o(1)$, since at most $O(\log n)$ layers, each with at most $(\log n)^{24}$ sites, occur. The residual stays in $[r/2,r]$ for large $n$. Completion at $z=cn/2$ is strictly separated from all previous denominators and valid since $z/(\log z)^{23}$ exceeds $Y$ by a factor tending to infinity. We will also use a variable separation below, with a modified cutoff.

\section{Pointwise results and the leading coefficient}\label{sec:pointwise}
\subsection{Large prime bases from denominator heights}
By Liu--Sawhney \cite[Theorem 1.5 of arXiv v1]{LS}, every $a/p$ with $1\le a<p$ has a representation by distinct unit fractions with denominators bounded by
\[ p\log p\,(\log\log p)^3(\log\log\log p)^{O(1)}.\]
For large $p$ this is at most $pB$, where $B=\lceil\log p\,(\log\log p)^4\rceil<p$. Multiplying by $p$ and reducing modulo $p$ retains only denominators of the form $pv$, $1\le v\le B$, since all denominators are below $p^2$. Consequently the inverse subset sums of $[1,B]\cap\N$ cover $\F_p$ (use the empty sum for zero). Yokota's earlier height bound \cite{Yokota}, as quoted in \cite{LS}, gives the same conclusion with $B=\lceil\log p\,(\log\log p)^5\rceil$.

To prove Theorem~\ref{thm:large}, use instead the cutoff $Y'=n/(\log n)^{30}$ in the layer argument. The direct low case is unchanged. For every active layer write $t_j=n/p^j\ge t\ge(\log p)^{1+\epsilon}$. Uniformly for $p$ sufficiently large, $t_j\ge12B$. Set $d=\lfloor t_j/(2B)\rfloor$, decrementing by one if $p\mid d$. Then $d$ is a positive $p$-unit and $t_j/3\le dB\le t_j/2$. The dilated pool $d[1,B]$ covers every residue by inverse subset sums, since dilation multiplies residues by $d^{-1}$. It lies in $[t_j/(3B),t_j/2]$. Thus each selected denominator is in $[n/(3B),n/2]$, and all layers together cost $O(B^2\log n/n)=o(1)$; here $B\le(\log n)^2$ for large $n$. As before the reduced residual has largest prime power at most $\max(Y',P^*(\den r),(\log n)^{30})$. Completion at $z=n/(4B)$ is valid since $z/(\log z)^{23}\ge n/(4(\log n)^{25})$, which strictly exceeds this maximum eventually. It uses only smaller denominators. The onset is uniform in $p\ge p_0$ and the exponent $\nu$, proving Theorem~\ref{thm:large}.

\subsection{Fixed prime bases}
Use the original cutoff $Y$. If $t>p$, the $p$ consecutive integers $t-p,\ldots,t-1$ contain every nonzero residue modulo $p$. Each unit in the interval is at least $t/(2p)$: if $p<t<2p$, this follows from $t-p\ge1>t/(2p)$, and for $t\ge2p$ from $t-p\ge t/2$. One inverse suffices for any nonzero target, and none is needed for zero.

If $t<p$, then for large $n$ we necessarily have $p^\nu>Y$ and $\nu>v_p(\den r)$. Any admissible representation, multiplied by $p^\nu$ and reduced modulo $p$, gives a zero sum of inverses on $[1,t]$ containing $t$. Conversely such a subset gives the endpoint and precisely the top correction. These denominators are at least $n/p$. At each lower active layer $t_j=p^{\nu-j}t$ is a multiple of $p$ and at least $p$. The interval $t_j-p,\ldots,t_j-1$ contains representatives of all nonzero residues, each unit at least $t_j/(2p)$ (exclude zero if $t_j=p$). Use one term or none. All denominators are at least $n/(2p)$; the mass is $o(1)$ for fixed $p$. Completion at $n/(4p)$ works. The direct low case was already handled; $t=p$ contradicts $p\nmid t$. This proves Theorem~\ref{thm:fixed}, uniformly in $t$ for fixed $p,r$.

\subsection{Counting the leading term}\label{sec:leading}
Ignore $n<X/L^3$, costing $o(X/L)$. For the original cutoff $Y$, a high proper-power factor $P^*(n)=q^j>Y\ge X/L^{27}$ with $j\ge2$ has at most $L^{27}$ multiples up to $X$. There are at most $\sqrt X\log_2 X$ such powers up to $X$ (here $\log_2$ is base two). This costs $O(\sqrt X L^{28})=o(X/L)$. The remaining high case has $n=pt$, $p>X/L^{27}$, $t<L^{24}$. By Theorem~\ref{thm:large}, for every fixed $\delta>0$ a failure has $t<L^{1+\delta}$ for large $X$.

For $1\le K\le L^C$ with $C$ fixed, count pairs of a prime $p$ and a positive integer $t\le K$ with $X/L^3\le pt\le X$. Distinct pairs give distinct integers because $p>\sqrt X$ eventually. With $C_X(K)$ denoting their number, the prime number theorem (PNT) gives
\begin{align}\label{eq:pairs}
 C_X(K)&=\sum_{1\le t\le K}\left(\pi(X/t)-\pi(X/(L^3t))+O(1)\right)\notag\\
 &=\frac XL(\log K+O_C(1)).
\end{align}
Indeed $\pi(X/t)=X/(tL)+O_C(X(1+\log t)/(tL^2))$. The summed error is $O_C(X(1+\log K)^2/L^2)=o(X/L)$, the lower endpoint contributes $O_C(X(1+\log K)/L^4)$, and rounding costs $O(K)$.

For a lower bound restrict to $t\le L/4$, $X/L^3\le pt\le X$. Then $p>\sqrt X$ and $p\nmid\den r$. Multiplying a hypothetical representation by $p$ and reducing modulo $p$ forces a nonempty inverse zero sum among $1,\ldots,t$, including $t$. On clearing denominators by $D_t$, its numerator is positive and at most $D_t(1+\log t)\le D_{\lfloor L/4\rfloor}(1+\log L)$. The PNT in the form $\log D_u\sim u$ gives a logarithm at most $(1/4+o(1))L<\log p$, a contradiction. Thus \eqref{eq:pairs} bounds the limiting lower ratio by 1, and the upper count with $K=L^{1+\delta}$ bounds the upper ratio by $1+\delta$. Taking the infimum over fixed $\delta>0$ proves $E_r(X)\sim X\log L/L$. No choice of $\delta$ depending on $X$ is used here.

\section{Entropy of proportional windows}\label{sec:entropy}
\begin{lemma}\label{lem:entropy}
As $u\to\infty$,
\begin{align}
 c(u)&=\frac{u}{\log u}\bigl(H(\log u)+O(1)\bigr),\label{eq:rec}\\
 H(u)&\sim\log\log u\,H(\log u),\qquad H(u)=(\log\log u)^{1+o(1)}.\label{eq:growth}
\end{align}
Consequently $c(aT(L))\sim aL$ uniformly for $a$ in any fixed compact subinterval of $(0,\infty)$.
\end{lemma}
\begin{proof}
Fix small $b>0$, for example $b=1/4$. For height $u$ use marker primes $q>u/(b\log u)$. These exceed $\sqrt u$ eventually, and their multiples in the window form disjoint blocks $qv$ with $v\in[u/(3q),u/q]\cap\N$. Distinct rational subsums of a block's cofactor interval are distinguished modulo $q$: a nonzero difference cleared by $D_{\lfloor b\log u\rfloor}$ has absolute numerator $O(D_{\lfloor b\log u\rfloor})=u^{b+o(1)}<q$, since the reciprocal mass of a proportional window is bounded. With the core fixed empty, equality of two sums over marker blocks implies equality in each block by multiplication by its marker $q$ and reduction modulo $q$. Thus the product of the block counts is a lower bound on the whole count. The product of the block counts times the core count is an upper bound. The remaining core has lcm logarithm $O(u/\log u)$: its primes are at most $u/(b\log u)$ and the extra prime-power contributions are $O(\sqrt u\log u)$. Its bounded mass gives a log cardinality of the same order. Therefore
\[c(u)=\sum_{u/(b\log u)<q\le u}c(u/q)+O(u/\log u).\]
On $[1,b\log u]$ the supremum and total variation of $c$ are $O(\log u)$: insertion or deletion of one bit changes log cardinality by at most $\log2$, including the two changes at a simultaneous entry and exit. No monotonicity of $c$ is assumed. The PNT with discrepancy $O(u/\log^4 u)$ uniformly in the marker range and partial summation (including singleton boundaries) replace the sum by its integral with error $O(u/\log u)$. Substituting $v=u/q$ gives
\[ u\int_1^{b\log u}\frac{c(v)}{v^2\log(u/v)}\,dv.\]
Replacing $\log(u/v)$ by $\log u$ costs $O((\log\log u)^2/\log u)$ inside the prefactor $u/\log u$, using $c(v)\le v\log2$. Extending the upper limit to $\log u$ costs $O(1)$ there. This proves \eqref{eq:rec}.

Primes in $(v/2,v]$ alone give distinct subset sums by reduction at each prime, so $H(u)\gg\log\log u$. Integrating the recurrence from a fixed sufficiently large start gives
\[H(u)\ll(1+\log\log u)(1+H(\log u))\ll(\log\log u)^2,\]
where the last step first uses the bit bound $H(z)=O(\log z)$. In turn $1+H(\log z)=O(1+(\log\log\log z)^2)=o(H(z))$. For each fixed $0<d<1$, integrating $1/(v\log v)$ on $[z^d,z]$ gives
\[H(z)-H(z^d)\ll_d 1+H(\log z)=o(H(z)).\]
Since $H$ is nondecreasing, we have $H(\log v)\sim H(\log u)$ uniformly on the range $\exp((\log u)^d)\le v\le u$. Integrating \eqref{eq:rec} on this interval gives a limiting lower ratio at least $1-d$ for $H(u)/(\log\log u\,H(\log u))$; integration over the whole interval from a fixed large start gives upper ratio at most 1. The integrated additive error $O(\log\log u)$ is relatively negligible. Letting $d$ decrease after taking limits proves the first part of \eqref{eq:growth}. The upper bound on $H(\log u)$ and lower bound on $H(u)$ then give the second part. For $F=H(\lambda)$ we have $F\to\infty$, $F=\lambda^{o(1)}$, and $T=L\lambda/F$. Uniformly for fixed compact positive ranges of $a$, $\log(aT)=\lambda+O(\log\lambda)$ and $H(\log(aT))\sim H(\lambda)$ by slow variation and monotonicity. Now \eqref{eq:rec} gives $c(aT)\sim aL$.
\end{proof}

\section{Generic modular coverage}\label{sec:coverage}
The proof uses the architecture of Chen \cite[Sections 3--4, especially pp.~9--10]{ChenEntropy}: reserve a Fourier-suppressing resource and split the remaining entropy into two distinct-value pools. We give the estimates directly for the proportional window; in particular, the construction below uses only products of row and column primes in that window.
\begin{lemma}\label{lem:coverage}
Let $x=3T(L)$, $L=\log X$. Outside a set of $O(X\exp(-\lambda^2))$ primes in $(X/L^{64},X]$, the reciprocal subset sums of $[x/3,x]\cap\N$ cover all of $\F_p$.
\end{lemma}
\begin{proof}
Put $F=H(\lambda)$ and use the marker blocks of Lemma~\ref{lem:entropy}. Reserve a rectangle of products $RS$ with row primes and column primes in the respective bands
\[R\in[20L,30L],\qquad S\in[0.020x/L,0.030x/L].\] Products lie in $[0.4x,0.9x]$ and are distinct since the bands are disjoint. All row primes are markers since $x/(b\log x)=O(L/F)=o(L)$. Denote the counts of row and column primes by $N,m$, respectively, the largest column prime by $S_*$, and the column product by $D$. By the PNT,
\[ N\sim10L/\lambda,\quad m\asymp\lambda/(F\log\lambda),\quad \log D\asymp\lambda/F,\quad Nm=o(L).\]
In particular $D=L^{o(1)}$. Removing the entire row blocks from the other pools costs at most $O(Nx/L)=O(L/F)=o(L)$ bits. The remaining marker entropy is $(3+o(1))L$ by Lemma~\ref{lem:entropy} and the $O(x/\log x)$ core bound. Each block contributes $O(\lambda)$ bits. Partition whole remaining blocks into two disjoint pools, each with log cardinality of distinct rational sums at least $1.2L$; this is possible by the product decoding and the upper bound on each block. Both pools are disjoint from the rectangle.

\subsection*{Rectangle energy and exceptional pairs}
Put $Z=\lambda^8$. For a tested prime $p$ and canonical frequency $1\le h<p$, define the energy
\[\mathcal E_p(h)=\sum_{R,S}\norm{h(RS)^{-1}/p}^2,\]
where the inverse is modulo $p$ and the norm is distance to the nearest integer. Suppose $\mathcal E_p(h)\le Z$. Let $u_{RS}$ be the centered representative of $h(RS)^{-1}$ modulo $p$. Drop every row containing $|u_{RS}|>p/(4S_*)$, at most $16S_*^2 Z=o(N)$ rows, and any row whose energy exceeds $8Z/N$, at most $N/8$ rows. More than $3N/4$ survive. On each surviving row all integers $Su_{RS}$ are congruent modulo $p$ to $hR^{-1}$ and lie in $[-p/4,p/4]$, hence equal an integer $v_R$ divisible by $D$. From the row energy, $|v_R|\le pS_*\sqrt{8Z/(Nm)}$. Consequently
\begin{align*}
 k_R&=(Rv_R-h)/p\in\Z,\\
 |k_R|&\le1+30LS_*\sqrt{8Z/(Nm)},\qquad k_R\equiv-hp^{-1}\pmod D.
\end{align*}
Here $p>D$ eventually. Record the common residue modulo $D$, a subset of $j=\lceil2L/\log(20L)\rceil+1$ surviving row primes, and their $k_R$ values in increasing order of the primes. There are enough surviving rows since $j\sim 2L/\lambda$. If two pairs $(p,h),(p',h')$ have the same record, each recorded $R$ divides $hp'-h'p$. Their product exceeds $X^2$, while $|hp'-h'p|<X^2$. Thus the determinant is zero, and since both fractions are reduced, the pairs coincide.

The radius bound is at most $B=\sqrt L\,\lambda^{C_0}$ for a fixed sufficiently large $C_0$, by the displayed PNT estimates and $S_*=O(\lambda/F)$. Since $\log D=\Theta(\lambda/F)=o(\lambda)$, we have $B/D\to\infty$ and $1+2B/D\ll B/D$. The log number of records is therefore at most
\[\log D+N\log2+j(\lambda/2+C_0\log\lambda+O(1)-\log D)
 \le L-\Omega(L/F).\]
Indeed $j\lambda/2=L+O(L/\lambda+\lambda)$, $j\log D\asymp L/F$, and $L\log\lambda/\lambda+\lambda=o(L/F)$. Since $L/F\gg\lambda^2$, the number of primes admitting such a nonzero frequency is $O(X\exp(-\lambda^2))$. This is an injection on actual pairs, not a probabilistic assumption about primes.

\subsection*{Collision average and inversion}
Here we use the collision-averaging and two-pool Cauchy--Schwarz argument of Chen \cite[Sections 3--4]{ChenEntropy}, with the disjoint window pools constructed above.
For each of the other two pools choose uniformly among its distinct rational sums, fixing a realizing subset for every value. Write $\phi_p(h)$ for its characteristic function after reduction modulo $p$. Orthogonality for two independent draws $U,U'$ gives $\sum_{h\bmod p}|\phi_p(h)|^2=p\Pr(U\equiv U'\pmod p)$. Summing over the tested prime band yields
\begin{equation}\label{eq:collision}
 \sum_{X/L^{64}<p\le X}\sum_{h\bmod p}|\phi_p(h)|^2\ll X(1+x/L).
\end{equation}
The rational diagonal contributes at most $X^2\exp(-1.2L)$. For an off-diagonal pair, clearing by $D_x$ gives a nonzero integer of log absolute size $O(x)$, so at most $O(x/L)$ distinct prime divisors in the tested band, each weighted by at most $X$. The clearing denominator is a unit for each such prime. Averaging gives \eqref{eq:collision}.

For each pool Markov's inequality discards primes whose squared Fourier norm exceeds $\exp(Z/2)$. Their number is at most
\[ O(X(1+x/L)\exp(-Z/2))=o(X\exp(-\lambda^2)).\] For every remaining prime, independently choose fair bits in the rectangle and one rational value from each pool. The rectangle's nonzero Fourier factors have modulus at most $\exp(-2Z)$, using $|\cos(\pi z)|\le\exp(-2\norm z^2)$. Cauchy--Schwarz bounds the sum over nonzero frequencies of the product of the two other absolute Fourier factors by $\exp(Z/2)$. Thus the full nonzero Fourier sum is at most $\exp(-3Z/2)<1$. By inversion each residue has strictly positive probability. Since all three pools have disjoint integer supports, every sampled total corresponds to a subset of the original window. This proves the lemma.
\end{proof}

\section{Proof of the refined count}\label{sec:refined}
Let $C_{\rm full}(u)$ be the log cardinality of reciprocal subset sums of $[1,u]\cap\N$. Partition that interval into geometric windows at heights $v=u/3^j$, assigning shared endpoints only once, down to height $\sqrt u$, and at most $O(\sqrt u)$ remaining bits. The product of the window counts is an upper bound, even if sums collide. Lemma~\ref{lem:entropy}, monotonicity of $H$, and $\log v\ge\frac12\log u$ give, for an absolute constant $C$ and large $u$,
\begin{equation}\label{eq:full} c(u)\le C_{\rm full}(u)\le C\frac{uH(\log u)}{\log u}.\end{equation}
For the lower bound put $K_-=\lfloor aT(L)\rfloor$ with a sufficiently small fixed $a>0$. Equation~\eqref{eq:full} and the slow variation in Lemma~\ref{lem:entropy} give $C_{\rm full}(K_-)\le L/2$ eventually. Nonempty sums on $[1,K_-]$ give at most $\exp(L/2)$ positive integers when cleared by the common denominator $D_{K_-}$; all have log height $O(K_-)$ by the PNT and the harmonic mass bound. Any admissible $pt$ with $t\le K_-$ and $X/L^3\le pt\le X$ must have $p$ dividing one of these numerators, by the projection of Section~\ref{sec:leading}. Here $p\ge X/(L^3K_-)>X/L^{64}$ and $p\nmid D_{K_-}$. There are $O(\exp(L/2)K_-/L)$ primes allowing possible successes, each contributing at most $K_-$ endpoints. Their total is $o(X/L)$ since $K_-=L^{1+o(1)}$. Thus
\[ E_r(X)\ge C_X(K_-)-o(X/L).\]

For the upper bound use the original cutoff $Y$ and discard the small-$n$ and high proper-power cases as in Section~\ref{sec:leading}. In the high ordinary-prime case $n=pt$, $p>X/L^{27}$, $t<L^{24}$, assume $t\ge12x=36T(L)$, where $x=3T(L)$. Set $d=\lfloor t/(2x)\rfloor$. Then $t/3\le dx\le t/2$, $p>dx$, and the dilated window $d[x/3,x]$ is in $[t/9,t/2]$. For a good prime in Lemma~\ref{lem:coverage}, request the undilated residue $-d/t$ to obtain $-1/t$ after dilation. Adjoin those denominators $pk$ to $n$; they lie in $[n/9,n/2]$, cancel the prime $p$ from the reduced residual denominator and cost $O(L^{24}/n)=o(1)$. All other prime powers are bounded by $\max(t,P^*(\den r))$. Martin's completion lemma at $n/10$ finishes. Each discarded prime contributes at most $L^{24}$ possible endpoints, and their total $O(XL^{24}\exp(-\lambda^2))$ is $o(X/L)$. Consequently
\[E_r(X)\le C_X(36T(L))+o(X/L).\]
Using \eqref{eq:pairs} on both sides, $\log K_-=\log T(L)+O(1)$ gives \eqref{eq:count}. Finally $\log T(L)=\lambda+\log\lambda-\log H(\lambda)$, and \eqref{eq:growth} gives $\log H(\lambda)=o(\log\lambda)$. This establishes Theorem~\ref{thm:count}. The implicit negative correction is unbounded; replacing $H$ by its first-order growth law inside the bounded-error formula would require additional precision. We do not obtain a sharp individual-prime transition or an absolute constant third-order remainder.

\section{Comparison with the prior claimed entropy scale}\label{sec:comparison}
Chen \cite[Theorem 1.2]{ChenEntropy} claims generic full modular coverage above a fixed multiple of the inverse full-segment entropy height $b(P)$, defined by the first crossing of $\log P$. The following comparison is conditional on that claim, not an input to our proofs. For dyadic prime bands meeting $(X/L^{27},X]$ we have $\log P=L+O(\lambda)$. Equation~\eqref{eq:full} gives $C_{\rm full}(\lfloor aT\rfloor)\le L/2$ for small fixed $a>0$, while $C_{\rm full}(\lfloor3T\rfloor)\ge c(\lfloor3T\rfloor)=(3+o(1))L$. Thus $b(P)$ is between these two heights. Chen's claimed coverage at factor 3 would furnish a pool in $[1,9T]$, sufficient for the top residue $-1/t$ when $t\ge10T$. The corresponding denominators are at least $p$, their reciprocal mass is $O(T/p)$, and completion at $p/2$ works; the other prime powers are at most $\max(t,P^*(\den r))$. The claimed dyadic exceptional estimate $O(P\exp(-c(\log\log P)^2))$ summed over the bands and multiplied by $L^{24}$ is $o(X/L)$. Together with our lower bound this would also give \eqref{eq:count}. Hence the antecedent is close even at the level of the endpoint formula. The present proof of Lemmas~\ref{lem:entropy} and \ref{lem:coverage} does not assume Chen's statements.

\end{document}